\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\usepackage{fancyvrb}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Dyck factors of the paperfolding sequence: lengths and nesting depth}
\author{Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}\\ ORCID 0009-0006-8032-7848}
\date{December 6, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study Dyck factors in both complementary encodings of the regular paperfolding sequence, resolving the length conjecture of Mol, Rampersad and Shallit in the OEIS A014707 convention and determining the full length spectrum in A014577. The A014707 lengths are exactly $2^k-2^i$ with $1\le i<k$; this confirms the conjecture after excluding its odd-length case $i=0$. In the complementary convention A014577, the lengths are exactly the integers whose binary expansion is $1^\alpha(01)^j0^\beta$ with $\alpha,\beta\ge1$ and $j\ge0$. Thus the conjecture read literally is false: length $1$ is impossible, and $10$ is a Dyck length in the complementary convention. For every length $n>0$ reachable in either orientation, the maximum nesting depth is exactly $\lfloor\log_2 n\rfloor$, and each orientation realizing $n$ attains this maximum. The general upper bound holds for every Dyck window of even length $n\ge2$. The proofs use the classical identity between the paperfolding balance and the number of runs in binary expansions, together with block reflections and a classification of records. The main results are formalized in Lean~4 and checked by the Lean kernel.
\end{abstract}


\section{Introduction}

A finite word over $\{0,1\}$ is a \emph{Dyck word} if, reading $0$ as a left parenthesis and $1$ as a right parenthesis, it is a balanced string of parentheses: it has as many $0$'s as $1$'s, and every prefix has at least as many $0$'s as $1$'s. The empty word is a Dyck word.

Mol, Rampersad and Shallit \cite{mrs} studied the Dyck factors of automatic sequences. For the Thue--Morse sequence, the Fibonacci word, the period-doubling sequence and the Rudin--Shapiro sequence they described the Dyck factors, partly with the theorem prover \texttt{Walnut}. Their Theorem~4.1 gives an effectively constructible automaton for Dyck factors and their nesting levels under a running-sum synchronization condition. Their Section~4 illustrates the method with \texttt{Walnut}. That general result does not itself give a nesting-depth formula for the paperfolding sequence. Their paper fixes $0$ as the left and $1$ as the right parenthesis, and closes Section~6 with the following conjecture.

\begin{quote}
\textbf{Conjecture 6.5 of \cite{mrs}.} The paperfolding sequence has a Dyck factor of length $n$ iff $n$ is of the form $2^k-2^i$ for $0\le i<k$.
\end{quote}

Two remarks are needed before the statement can be proved or refuted. First, a Dyck word has even length, while $2^k-2^0$ is odd; also the empty word is a Dyck factor of length $0$, which is not of the given form. The statement can therefore only hold for $n\ge1$ and with $i\ge1$. Second, the regular paperfolding sequence has two $0/1$ encodings that are complements of each other, and the paper does not say which one it uses. Write $n=2^k(2m+1)$ for $n\ge1$. The sequence
\[
\mathbf p=(p_n)_{n\ge1},\qquad p_n=m\bmod 2,
\]
is $\mathbf p=0010011000110110\cdots$, and its complement is $\overline{\mathbf p}=1101100111001001\cdots$. In the OEIS \cite{oeis} they are A014707 and A014577 (both with offset $0$, so that the term of index $n$ there is our $p_{n+1}$ or $\overline p_{n+1}$), and both entries name their sequence the regular paper-folding sequence. Since $0$ is fixed as the left parenthesis, passing to the complement exchanges the left and right parentheses, so the two encodings have different Dyck factors.

We determine both length spectra. Once the possible lengths are known, the natural quantitative question is the maximum nesting depth at each such length; we answer it uniformly in both orientations. Our three main theorems are as follows.

\begin{theorem}\label{main}
Let $n\ge1$. The sequence $\mathbf p$ (OEIS A014707) has a Dyck factor of length $n$ if and only if $n=2^k-2^i$ for some integers $1\le i<k$.
\end{theorem}

\begin{theorem}\label{maincomp}
Let $n\ge1$. The sequence $\overline{\mathbf p}$ (OEIS A014577) has a Dyck factor of length $n$ if and only if
\[
n=2^\beta\Bigl((2^\alpha-1)4^j+\frac{4^j-1}{3}\Bigr)
\]
for some integers $\alpha,\beta\ge1$ and $j\ge0$. Equivalently, $n$ has binary expansion $1^\alpha(01)^j0^\beta$ with $\alpha,\beta\ge1$ and $j\ge0$. The first values are $2,4,6,8,10,12,14,16,20,24,26,28,30,32,40,42$.
\end{theorem}

\begin{theorem}\label{maindepth}
Let $n>0$ be the length of some nonempty Dyck factor of $\mathbf p$ or of $\overline{\mathbf p}$. Then the maximum nesting depth among all Dyck factors of length $n$, in both orientations, is
\[
\boxed{\lfloor\log_2 n\rfloor}.
\]
Furthermore, if $n$ is reachable in the A014707 orientation, that orientation attains the value; if $n$ is reachable in the A014577 orientation, that orientation also attains the value.
\end{theorem}

\begin{proposition}\label{prop}
\begin{enumerate}
\item[(a)] For $n=1=2^1-2^0$ neither $\mathbf p$ nor $\overline{\mathbf p}$ has a Dyck factor of length $n$. So the conjecture, read literally with $0\le i<k$, is false in either convention.
\item[(b)] The factor $\overline{p}_{11}\cdots\overline{p}_{20}=0010011101$ of $\overline{\mathbf p}$ (OEIS A014577) is a Dyck word of length $10$, and $10$ is not of the form $2^k-2^i$.
\end{enumerate}
\end{proposition}

Thus Theorem~\ref{main} confirms the conjecture for the convention of A014707 with $i\ge1$, while part~(b) of Proposition~\ref{prop} shows that the complementary convention has a different spectrum. Theorem~\ref{maincomp} describes that spectrum. Since $2^k-2^i$ (in binary, $1^{k-i}0^i$) is the case $\alpha=k-i$, $j=0$, $\beta=i$ of Theorem~\ref{maincomp}, the lengths of Theorem~\ref{main} form a strict subset of those of Theorem~\ref{maincomp}. To our knowledge, neither the complementary spectrum of Theorem~\ref{maincomp} nor the nesting-depth formula of Theorem~\ref{maindepth} has appeared in print before our preprints \cite{lengthsnote,depthnote}.

The proofs rest on the balance $B(t)$, which equals the number of runs $R(t)$ in the binary expansion of $t$, and on reflections inside blocks $[2^b,2^{b+1})$. Theorem~\ref{main} is proved in Section~\ref{sec:a707} by induction on $B(a)$. Theorem~\ref{maincomp} is proved in Section~\ref{sec:comp}: repeated reflection reduces any upper Dyck interval to one encoded by two records whose run counts differ by one; records have a closed form; and a four-case computation identifies the sum of two such records plus one. Conversely, every length in the stated spectrum is realized by an explicit pair of records. Section~\ref{sec:depth} proves the nesting bound and its attainability in both orientations. Section~\ref{sec:lean} describes the formalization. This paper supersedes our two earlier notes \cite{lengthsnote,depthnote}, which treated the length and nesting questions separately.

\section{Preliminaries}\label{sec:prelim}

\subsection{Balance, orientations and depth}

Let $s_j=+1$ if $p_j=0$ and $s_j=-1$ if $p_j=1$, and let
\[
B(t)=\sum_{j=1}^{t}s_j\qquad(t\ge0),
\]
so $B(0)=0$. The factor $p_{a+1}\cdots p_{a+n}$ is a Dyck word if and only if
\begin{equation}\label{dyck}
B(a+n)=B(a)\quad\text{and}\quad B(a+t)\ge B(a)\ \text{ for }0\le t\le n,
\end{equation}
because $B(a+t)-B(a)$ is the number of $0$'s minus the number of $1$'s in the prefix of length $t$ of the factor. We call this the \emph{lower orientation}. For the complement $\overline{\mathbf p}$ (A014577), the balance is $-B$, so the factor $\overline p_{a+1}\cdots\overline p_{a+n}$ is Dyck precisely when
\begin{equation}\label{up}
B(a+n)=B(a)\quad\text{and}\quad B(a+t)\le B(a)\ \text{ for }0\le t\le n.
\end{equation}
We call this the \emph{upper orientation}.

From the definition, $p_{2u}=p_u$ for $u\ge1$, and $p_{2u+1}=u\bmod2$ for $u\ge0$. Hence $s_{2u+1}=(-1)^u$.

\begin{lemma}\label{rec}
For $u\ge0$ and $e\in\{0,1\}$,
\[
B(2u+e)=B(u)+\begin{cases}0,& e\equiv u\pmod2,\\ 1,& e\not\equiv u\pmod 2.\end{cases}
\]
\end{lemma}
\begin{proof}
Splitting the sum by the parity of $j$,
\[
B(2u)=\sum_{j=1}^{u}s_{2j}+\sum_{j=0}^{u-1}s_{2j+1}=B(u)+\sum_{j=0}^{u-1}(-1)^j,
\]
and the last sum is $0$ for even $u$ and $1$ for odd $u$. Then $B(2u+1)=B(2u)+(-1)^u$, which is $B(u)+1$ for even $u$ and $B(u)$ for odd $u$.
\end{proof}

Let $R(t)$ be the number of runs (maximal blocks of equal digits) in the binary expansion of $t$, with $R(0)=0$. Appending a digit $e$ to the expansion of $u\ge1$ creates a new run exactly when $e$ differs from the last digit $u\bmod2$; at $u=0$ we have $R(0)=0$ and $R(1)=1$, which also agrees with Lemma~\ref{rec}. Hence $R$ satisfies the recursion of Lemma~\ref{rec} for all $u\ge0$, and by induction
\begin{equation}\label{br}
B(t)=R(t)\qquad(t\ge0).
\end{equation}
This identity is classical; see the OEIS entries A005811 and A034947 \cite{oeis}. In OEIS terms, $s_j$ is the Kronecker symbol $\bigl(\frac{-1}{j}\bigr)$ (that is, A034947$(j)$), and $R(t)$ is A005811$(t)$; the identity says that A005811 is the sequence of partial sums of A034947. We use $R$ in the combinatorial arguments below. In particular,
\begin{equation}\label{rrec}
R(2u+e)=R(u)+[e\ne u\bmod2],
\end{equation}
where $[P]$ is the Iverson bracket, equal to $1$ if $P$ holds and $0$ otherwise.

The following consequences are proved directly from Lemma~\ref{rec} in the formalization.
\begin{lemma}\label{facts}\begin{enumerate}
\item[(i)] $R(t)\ge1$ for $t\ge1$.
\item[(ii)] For $t\ge1$, $R(t)=1$ if and only if $t=2^a-1$ for some $a\ge1$.
\item[(iii)] (Reflection.) If $b\ge0$ and $2^b\le x<2^{b+1}$, then
\begin{equation}\label{reflect}
R(x)=1+R(2^{b+1}-1-x).
\end{equation}
\item[(iv)] If $t\ge1$ then $R(t)\le\lvert t\rvert_2$, the number of binary digits of $t$ (and $\lvert0\rvert_2=0$).
\end{enumerate}\end{lemma}
\begin{proof}
(i) and (ii): a positive integer has at least one run, and has exactly one run if and only if all its binary digits are $1$. (iii): since $2^b\le x<2^{b+1}$, the number $x$ has exactly $b+1$ binary digits, and $2^{b+1}-1-x$ is obtained by complementing them. The complement of the leading $1$ is $0$, so the complemented word, after its leading zeros are dropped, has exactly one run fewer than $x$. If $x=2^{b+1}-1$ the complement is $0$ and $R(0)=0$. (iv): every run occupies at least one digit.
\end{proof}

If $p_{a+1}\cdots p_{a+n}$ or $\overline p_{a+1}\cdots\overline p_{a+n}$ is a Dyck word, we call $[a,a+n]$ a \emph{Dyck window} and define
\[
\operatorname{depth}(a,n)
=\max_{0\le j\le n}|R(a+j)-R(a)|.
\]
For a nonempty Dyck window this equals the usual nesting depth of the parentheses, and also
\begin{equation}\label{depthrange}
\operatorname{depth}(a,n)
=\max_{0\le j\le n}R(a+j)-\min_{0\le j\le n}R(a+j).
\end{equation}
Indeed, in the lower orientation the minimum is $R(a)$, and in the upper orientation the maximum is $R(a)$.

\subsection{Blocks and alternating numbers}

We use blocks of length $2^b$. Concatenating the binary expansion of $q$ with the $b$-bit, zero-padded expansion of $u$, and subtracting the possible duplicated boundary run, gives the following block formula.

\begin{lemma}\label{block}
Let $b\ge1$, $q\ge0$ and $0\le u<2^b$. Then
\[
R(2^bq+u)=
\begin{cases}
R(q)+R(u),&q\text{ even},\\
R(q)+R(u)+1,&q\text{ odd and }u<2^{b-1},\\
R(q)+R(u)-1,&q\text{ odd and }u\ge2^{b-1}.
\end{cases}
\]
\end{lemma}
\begin{proof}
The $b$-bit padded expansion of $u$ has $R(u)+[u<2^{b-1}]$ runs. For $q=0$ the leading zeros are dropped, which removes $[u<2^{b-1}]$ runs, as in the even case below. For $q\ge1$, when the block is appended to $q$, a run is lost exactly when the last digit of $q$ equals the first padded digit. If $q$ is even, this loss is $[u<2^{b-1}]$. If $q$ is odd, it is $[u\ge2^{b-1}]$. Simplifying gives the three cases.
\end{proof}

Put
\begin{equation}\label{Adef}
A_b=\left\lfloor\frac{2^{b+1}}3\right\rfloor\qquad(b\ge0).
\end{equation}
Its binary expansion is the alternating word of length $b$ beginning with $1$, so $R(A_b)=b$, and $2^{b-1}\le A_b<2^b$ for $b\ge1$ (with $A_0=0$). If $0\le x<2^b$, then $R(x)\le b$, with equality only at $x=A_b$. Also $R(x)=1$ for a positive $x$ precisely when $x=2^s-1$ for some $s\ge1$.

\begin{corollary}\label{extrema}
Let $b\ge1$ and $q\ge0$, and write the points of the block $[2^bq,2^b(q+1))$ as $2^bq+u$ with $0\le u<2^b$. The minimum of $R$ on the block is $R(q)$, attained only at
\[
u=\begin{cases}0,&q\text{ even},\\2^b-1,&q\text{ odd},\end{cases}
\]
and the maximum is $R(q)+b$, attained only at
\[
u=\begin{cases}A_b,&q\text{ even},\\A_{b-1},&q\text{ odd}.\end{cases}
\]
Consequently every point of the block has value between $R(q)$ and $R(q)+b$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{block}. For odd $q$, the lower half has an added $1$ and $R(u)\le b-1$, while the upper half has a subtracted $1$ and $R(u)\le b$. The stated equalities follow from $R(u)=0$, $R(u)=1$, and $R(u)=b$ or $b-1$, respectively, together with the uniqueness assertions for $A_j$ and Mersenne numbers.
\end{proof}

We also need that consecutive run counts differ by one. This follows from \eqref{rrec} by induction on $q$: for odd $q$, the numbers $q$ and $q-1$ share $\lfloor q/2\rfloor$, and for even $q$ one reduces to $q/2$ and $q/2-1$; it does not depend on any parity rule for the sign of the difference.

\begin{lemma}\label{step}
For $q\ge1$, $R(q)-R(q-1)\in\{-1,1\}$.
\end{lemma}

\section{The A014707 length spectrum and literal counterexamples}\label{sec:a707}

\subsection*{The lengths $2^k-2^i$ occur}
Let $1\le i<k$, put $a=2^i-1$ and $n=2^k-2^i$, so $a+n=2^k-1$. By Lemma~\ref{facts}(ii), $R(a)=R(a+n)=1$, and by Lemma~\ref{facts}(i), $R(t)\ge1$ for every $t\ge a\ge1$. By \eqref{dyck}, $p_{a+1}\cdots p_{a+n}$ is a Dyck word of length $n$.

\subsection*{Only these lengths occur}
Suppose $p_{a+1}\cdots p_{a+n}$ is a Dyck word with $n\ge1$, and put $c=a+n$ and $h=R(a)$. By \eqref{dyck} and \eqref{br}, $R(c)=h$ and $R(t)\ge h$ for $a\le t\le c$. We prove by induction on $h$ that every pair $a<c$ with these properties has $c-a=2^k-2^i$ for some $1\le i<k$.

Since $c\ge1$, Lemma~\ref{facts}(i) gives $h=R(c)\ge1$, and then $a\ge1$ because $R(0)=0$.

If $h=1$, Lemma~\ref{facts}(ii) gives $a=2^i-1$ and $c=2^k-1$ with $i\ge1$, and $a<c$ gives $i<k$. Hence $c-a=2^k-2^i$.

Let $h\ge2$ and let $b$ be such that $2^b\le a<2^{b+1}$. The number $2^{b+1}-1$ satisfies $R(2^{b+1}-1)=1<h$, so it does not lie in $[a,c]$. Since $a<2^{b+1}$, this gives $c<2^{b+1}-1$, and the whole interval $[a,c]$ lies in $[2^b,2^{b+1})$. Let $\phi(x)=2^{b+1}-1-x$, and put $a'=\phi(c)$ and $c'=\phi(a)$. Then $a'<c'$ and $c'-a'=c-a$. By \eqref{reflect}, $R(\phi(x))=R(x)-1$ for every $x\in[a,c]$. Hence $R(a')=R(c')=h-1$, and every $t\in[a',c']$ has the form $\phi(x)$ with $x\in[a,c]$, so $R(t)=R(x)-1\ge h-1$. By induction, $c-a=c'-a'=2^k-2^i$ with $1\le i<k$. This proves Theorem~\ref{main}.

\begin{remark}
The proof shows a little more. A Dyck factor $p_{a+1}\cdots p_{a+n}$ with $R(a)=h$ is carried by $h-1$ reflections to a factor of the same length with $a=2^i-1$ and $a+n=2^k-1$, that is, the factor $p_{2^i}\cdots p_{2^k-1}$. In particular, the length $2^k-2^i$ is realized by the factor that starts at position $2^i$. On the other hand, no nonempty prefix of $\mathbf p$ is a Dyck word, since $R(t)\ge1>R(0)$ for $t\ge1$.
\end{remark}

\subsection*{Literal counterexamples}

For Proposition~\ref{prop}(a), a word of length $1$ has one letter and is not balanced.

For Proposition~\ref{prop}(b), the positions $11,\dots,20$ have $p=1,1,0,1,1,0,0,0,1,0$; this is the factor $1101100010$ of $\mathbf p$, and its complement is $0010011101$. The running balance of $0010011101$ is $1,2,1,2,3,2,1,0,1,0$, which never becomes negative and ends at $0$. For $0\le i<k$ the binary expansion of $2^k-2^i$ is $1^{k-i}0^i$, a single block of $1$'s followed by $0$'s (possibly none). The binary expansion of $10$ is $1010$, which has two blocks of $1$'s; so $10$ is not of this form.

\section{The A014577 length spectrum}\label{sec:comp}

By \eqref{up}, we call a pair $a<c$ an \emph{upper interval} if its endpoints have equal run count and $R$ never exceeds that value on $[a,c]$. The argument of Section~\ref{sec:a707} does not apply, because upper intervals are not confined to one block $[2^b,2^{b+1})$: for example $[10,20]$ from Proposition~\ref{prop}(b), and also $[6,8]$, $[5,9]$, $[11,17]$. We follow the interval through reflections, then read it as a pair of records.

\subsection{Reflection and the terminal interval}

\begin{lemma}\label{reflectupper}
Let $a<c$ be an upper interval with $\lvert a\rvert_2=\lvert c\rvert_2=b+1$, so $a,c\in[2^b,2^{b+1})$. Put $a'=2^{b+1}-1-c$ and $c'=2^{b+1}-1-a$. Then $a'<c'$, $c'-a'=c-a$, the pair $a'<c'$ is an upper interval, and $\lvert c'\rvert_2<b+1$.
\end{lemma}
\begin{proof}
The map $\phi(x)=2^{b+1}-1-x$ is a decreasing bijection of $[2^b,2^{b+1})$ onto $[0,2^b)$, so it carries $[a,c]$ onto $[a',c']$ and $c'-a'=c-a$. For $x\in[a,c]$ we have $R(\phi(x))=R(x)-1$ by \eqref{reflect}. Since $a'=\phi(c)$ and $c'=\phi(a)$, the same relation gives $R(a')=R(c')=R(c)-1=R(a)-1$, and for $a'\le t\le c'$, with $x=\phi(t)\in[a,c]$, $R(t)=R(x)-1\le R(a)-1=R(a')$. Thus \eqref{up} holds for $a'<c'$. Finally $a\ge2^b$, so $c'=2^{b+1}-1-a\le2^b-1$, which has at most $b$ binary digits.
\end{proof}

Iterating Lemma~\ref{reflectupper} strictly lowers the number of binary digits of the right end, so the process stops. At the terminal stage we have an upper interval $a<c$ with
\begin{equation}\label{terminal}
\lvert a\rvert_2<k:=\lvert c\rvert_2,\qquad\text{so } a<2^{k-1}\le c<2^k .
\end{equation}

\begin{lemma}\label{terminal2}
At the terminal stage \eqref{terminal}, $k\ge3$, $c<2^k-1$, and
\begin{equation}\label{halves}
2^{k-2}\le a<2^{k-1},\qquad 2^{k-2}\le y<2^{k-1},\qquad y:=2^k-1-c .
\end{equation}
\end{lemma}
\begin{proof}
First $a\ge1$: if $a=0$ then $R(a)=0<1\le R(c)$ by Lemma~\ref{facts}(i), contradicting $R(a)=R(c)$.

\emph{$k\ge3$}: if $k\le2$ then $c\in\{1,2,3\}$ and $a<c$. The values $R(0),R(1),R(2),R(3)$ are $0,1,2,1$. No pair $a<c$ in $\{0,1,2,3\}$ with $c\le3$ has $R(a)=R(c)$ and $\max_{[a,c]}R\le R(a)$: for $c=1$ we need $R(a)=1$ with $a<1$, i.e.\ $a=0$, but $R(0)=0$; for $c=2$ we need $R(a)=2$ with $a<2$, and no such $a$ exists; for $c=3$ we need $R(a)=1$ with $a<3$, so $a=1$, and $R(2)=2>1=R(a)$ lies in the interval.

\emph{$c<2^k-1$}: otherwise $c=2^k-1$, so $R(c)=1$ and $R(a)=1$, hence $a=2^i-1$ with $1\le i<k$ by Lemma~\ref{facts}(ii). Then $t=2^{k-1}+1$ satisfies $a\le2^{k-1}-1<t\le c$ because $k\ge3$, and $R(t)=R(2^{k-1})+1=3>1=R(a)$ since $2^{k-1}$ has binary expansion $10\cdots0$. This contradicts \eqref{up}.

From now on $k\ge3$ and $c<2^k-1$, so $y=2^k-1-c\ge1$.

\emph{$a\ge2^{k-2}$}: otherwise $a<2^{k-2}$, so $R(a)\le\lvert a\rvert_2\le k-2$ by Lemma~\ref{facts}(iv). Then $2^{k-2}\le A_{k-1}<2^{k-1}\le c$, so $a<A_{k-1}\le c$, and \eqref{up} gives $R(A_{k-1})\le R(a)\le k-2$. But the binary expansion of $A_{k-1}$ is the alternating word $1010\cdots$ of length $k-1$, so $R(A_{k-1})=k-1$. Contradiction.

\emph{$y\ge2^{k-2}$}: otherwise $y<2^{k-2}$, so $R(y)\le\lvert y\rvert_2\le k-2$. Since $c\in[2^{k-1},2^k)$, Lemma~\ref{facts}(iii) with $b=k-1$ gives $R(c)=1+R(y)$, hence $R(a)=R(c)=1+R(y)\le k-1$. Let $t=2^k-1-A_{k-1}$. Since $A_{k-1}<2^{k-1}<c$ and $A_{k-1}\ge2^{k-2}>y$, we have $y<A_{k-1}<2^{k-1}$, so $t\in(2^{k-1},c]$ and \eqref{up} gives $R(t)\le R(a)$. But $t\in[2^{k-1},2^k)$ and $2^k-1-t=A_{k-1}$, so $R(t)=1+R(A_{k-1})=k$. Contradiction. Finally $y<2^{k-1}$ because $c\ge2^{k-1}$.
\end{proof}

\subsection{Records}

Call $u\ge0$ a \emph{record} if $R(w)\le R(u)$ for every $w\le u$.

\begin{lemma}\label{pair}
Let $a<c$ be a terminal upper interval, $k=\lvert c\rvert_2$, $y=2^k-1-c$, and put
\[
u=2^{k-1}-1-a,\qquad v=2^{k-1}-1-y .
\]
Then $u$ and $v$ are records,
\begin{equation}\label{diff}
R(u)=R(v)+1,\qquad u+v+1=c-a .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{halves}, $a,y\in[2^{k-2},2^{k-1})$, so $u,v\in[0,2^{k-2})$ and Lemma~\ref{facts}(iii) gives $R(u)=R(a)-1$, $R(v)=R(y)-1$. Since $R(c)=1+R(y)$ and $R(c)=R(a)$, we get $R(u)=R(y)=R(v)+1$. Adding the definitions of $u$ and $v$ gives $u+v+1=2^k-1-a-y=2^k-1-a-(2^k-1-c)=c-a$.

For $w\le u$ put $z=2^{k-1}-1-w$. Then $z\in[a,2^{k-1})\subseteq[a,c]$, so $R(z)\le R(a)$ by \eqref{up}; and $z\in[2^{k-2},2^{k-1})$ gives $R(z)=1+R(w)$. Hence $R(w)\le R(a)-1=R(u)$, and $u$ is a record. For $w\le v$ put $z=2^{k-1}-1-w\in[y,2^{k-1})$ and $t=2^k-1-z\in[2^{k-1},c]$. Then $R(t)\le R(a)$ by \eqref{up}, so $R(w)=R(z)-1=R(t)-2\le R(a)-2=R(y)-1=R(v)$. Thus $v$ is a record.
\end{proof}

\subsection{The records in closed form}

For completeness we also define
\begin{equation}\label{Edef}
E_m=\frac{2^m-(-1)^m}{3}\quad(m\ge1),\qquad E_0=0 .
\end{equation}
Thus $A_1,A_2,\dots$ are $1,2,5,10,21,42,\dots$ (OEIS A000975), and $E_m$ is $0,1,1,3,5,11,21,\dots$ (OEIS A001045). Note that $A_b=2A_{b-1}+[b\ \text{odd}]$, that $E_m=2E_{m-1}+(-1)^{m-1}$, and that $3E_m=2^m-(-1)^m$ shows that $E_m$ is odd for $m\ge1$.

\begin{lemma}\label{minA}
For $p\ge1$: $A_p$ has $p$ runs, and every $u<A_p$ has at most $p-1$ runs.
\end{lemma}
\begin{proof}
The binary expansion of $A_p$ is the alternating word of length $p$ beginning with $1$, so it has $p$ runs. For the second claim, induct on $p$. For $p=1$ we have $A_1=1$ and $u=0$. For $p\ge2$ write $A_p=2A_{p-1}+[p\ \text{odd}]$. If $u<2A_{p-1}$, then $\lfloor u/2\rfloor<A_{p-1}$ and, by induction and \eqref{rrec}, $u$ has at most $(p-2)+1=p-1$ runs. Otherwise $u=2A_{p-1}$, which requires $p$ odd; then $u$ differs from $A_{p-1}$ by appending the digit $0$, which equals the last digit of $A_{p-1}$ because $p-1$ is even, so $u$ has $p-1$ runs.
\end{proof}

\begin{lemma}\label{criterion}
$u$ is a record if and only if $u<A_{R(u)+1}$.
\end{lemma}
\begin{proof}
If $u<A_{R(u)+1}$ and $w\le u$, then $w<A_{R(u)+1}$, so $R(w)\le R(u)$ by Lemma~\ref{minA}. If $u\ge A_{R(u)+1}$, take $w=A_{R(u)+1}\le u$; it has $R(u)+1$ runs, so $u$ is not a record.
\end{proof}

\begin{lemma}\label{values}
Let $p\ge1$, and let $m$ range over $1\le m\le p-2$ with $m\equiv p\pmod2$. Then
\[
R(A_p)=p,\qquad R(A_p-E_m)=p-1,\qquad 0<A_p-E_m<A_p,
\]
the last digit of $A_p-E_m$ is $[p\ \text{even}]$, and both $A_p$ and $A_p-E_m$ are records. For $p\ge3$ also $A_{p-1}<A_p-E_m$.
\end{lemma}
\begin{proof}
$R(A_p)=p$ is Lemma~\ref{minA}. For the other claims, note first that the range $1\le m\le p-2$ is nonempty only for $p\ge3$, and then $E_m\le2^m\le2^{p-2}<2^{p-1}\le A_p$, so $A_p-E_m>0$; and $A_p-E_m\le A_p-1<A_p$. We prove, by induction on $m$ for all $p\ge m+2$ with $p\equiv m\pmod2$, that $R(A_p-E_m)=p-1$ and $(A_p-E_m)\bmod2=[p\ \text{even}]$. For $m=1$ (so $p$ is odd): $A_p$ ends in $01$, hence $A_p-1$ ends in $00$, has $p-1$ runs, and has last digit $0=[p\ \text{even}]$. For $m\ge2$, the two recursions give
\begin{equation}\label{dstep}
A_p-E_m=2(A_{p-1}-E_{m-1})+[p\ \text{even}],
\end{equation}
and $[p\ \text{even}]=1-[p-1\ \text{even}]$ differs from the last digit of $A_{p-1}-E_{m-1}$, which is $[p-1\ \text{even}]$ by the induction hypothesis. So \eqref{rrec} adds one run and the last digit is $[p\ \text{even}]$.

Finally, $A_p<A_{R(A_p)+1}=A_{p+1}$ and $A_p-E_m<A_p=A_{(p-1)+1}=A_{R(A_p-E_m)+1}$, so Lemma~\ref{criterion} shows that both are records. For $p\ge3$, $E_m\le2^{p-2}<A_{p-1}+[p\ \text{odd}]=A_p-A_{p-1}$ (here $A_{p-1}=\lfloor2^p/3\rfloor\ge2^{p-2}$, with equality only at $p=3$, where $[p\ \text{odd}]=1$), so $A_p-E_m>A_{p-1}$.
\end{proof}

\begin{lemma}\label{goodstep}
Let $w$ be one of $0$, $A_p$ ($p\ge1$), or $A_p-E_m$ ($p\ge2$, $1\le m\le p-2$, $m\equiv p\pmod2$), let $e\in\{0,1\}$, and suppose $2w+e$ is a record. Then $2w+e$ is again one of these numbers.
\end{lemma}
\begin{proof}
If $w=0$ then $2w+e\in\{0,1\}$, and $1=A_1$. If $w=A_p$: for $p$ even, $A_{p+1}=2A_p+1$, so $e=1$ gives $A_{p+1}$ and $e=0$ gives $A_{p+1}-1=A_{p+1}-E_1$ with $1\le p-1=(p+1)-2$ and $1\equiv p+1\pmod2$; for $p$ odd, $A_{p+1}=2A_p$ and $e=0$ gives $A_{p+1}$, while $e=1$ gives a number with $R=p$ (since $A_p$ ends in $1$ when $p$ is odd) and $2A_p+1>A_{p+1}=A_{R+1}$, not a record. If $w=A_p-E_m$: by Lemma~\ref{values}, $p\ge3$, $w>A_{p-1}$, $R(w)=p-1$ and $w\bmod2=[p\ \text{even}]$. If $e=w\bmod2$, then $R(2w+e)=p-1$ and $2w+e\ge2w=2A_p-2E_m\ge A_p=A_{R+1}$ because $2E_m\le2^{p-1}\le A_p$, so $2w+e$ is not a record. Hence $e=1-[p\ \text{even}]=[p+1\ \text{even}]$, and then $2w+e=2(A_p-E_m)+[p+1\ \text{even}]=A_{p+1}-E_{m+1}$ by \eqref{dstep} with $p+1$ and $m+1$, where $m+1\le p-1=(p+1)-2$ and $m+1\equiv p+1\pmod2$.
\end{proof}

\begin{lemma}\label{divtwo}
If $u>0$ is a record, then $\lfloor u/2\rfloor$ is a record.
\end{lemma}
\begin{proof}
Let $w=\lfloor u/2\rfloor$, so $u=2w+u\bmod2$, and let $w'<w$. Then $2w'$ and $2w'+1$ are $\le u$, so $R(2w'),R(2w'+1)\le R(u)$. By \eqref{rrec}, $R(2w')=R(w')+[w'\ \text{odd}]$ and $R(2w'+1)=R(w')+[w'\ \text{even}]$; adding the two inequalities gives $2R(w')+1\le2R(u)$, so $R(w')\le R(u)-1\le R(w)$ because $R(u)\le R(w)+1$. Hence $w$ is a record.
\end{proof}

\begin{theorem}\label{records}
The records are exactly the numbers
\[
0,\qquad A_p\ (p\ge1),\qquad A_p-E_m\ (p\ge2,\ 1\le m\le p-2,\ m\equiv p\pmod2),
\]
and these are pairwise distinct; their run counts are $0$, $p$, $p-1$ respectively.
\end{theorem}
\begin{proof}
All listed numbers are records by Lemma~\ref{values} (and $0$ trivially). Conversely, we prove by strong induction on $u$ that every record $u$ is listed. Let $u$ be a record. If $u=0$ we are done. Otherwise $w=\lfloor u/2\rfloor<u$ is a record by Lemma~\ref{divtwo}, so by the induction hypothesis $w$ is listed; since $u=2w+(u\bmod2)$ is a record, Lemma~\ref{goodstep} shows that $u$ is listed. Distinctness: $0$ is smaller than all other listed numbers; two values $A_p$ have different binary lengths; for a fixed $p$, $A_p-E_m<A_p$ by Lemma~\ref{values}, and two values $A_p-E_m$ differ because $E_{m+2}-E_m=2^m>0$, so $E_m$ is strictly increasing along the parity class selected by $p$; finally, for $p<q$ every listed value with parameter $p$ is smaller than every listed value with parameter $q$, since $A_q>A_{q-1}\ge A_p>A_p-E_{m'}$ and, for $q\ge3$, $A_q-E_m>A_{q-1}$ by Lemma~\ref{values}.
\end{proof}

\subsection{Four cases}

Write
\[
S(\alpha,\beta,j)=2^\beta\Bigl((2^\alpha-1)4^j+\frac{4^j-1}{3}\Bigr);
\]
the identity $3S(\alpha,\beta,j)=2^\beta\bigl((3\cdot2^\alpha-2)4^j-1\bigr)$ holds because $3\mid4^j-1$, so $3\,(4^j-1)/3=4^j-1$.

\begin{theorem}\label{four}
Let $u,v$ be records with $R(u)=R(v)+1$, and put $n=u+v+1$. Then $n=S(\alpha,\beta,j)$ for some $\alpha,\beta\ge1$ and $j\ge0$.
\end{theorem}
\begin{proof}
By Theorem~\ref{records} write $u=A_p-E_a$ and $v=A_q-E_b$ with $a\in\mathcal I_p$, $b\in\mathcal I_q$, where $\mathcal I_p=\{0\}\cup\{m:1\le m\le p-2,\ m\equiv p\pmod2\}$, and $A_0=E_0=0$. Then $R(u)=p-[a>0]$ and $R(v)=q-[b>0]$, so
\begin{equation}\label{cases}
p-[a>0]=q-[b>0]+1 .
\end{equation}
There are four cases.

\emph{(i) $a=b=0$, $p=q+1$.} Here $n=A_{q+1}+A_q+1=2^{q+1}$ by $A_{q+1}=2A_q+[q\ \text{even}]$ and $3A_q=2^{q+1}-r_q$ with $r_q=2-[q\ \text{odd}]$. So $n=S(1,q+1,0)$.

\emph{(ii) $a=0$, $b\ge1$, $p=q$.} Here $n=2A_q+1-E_b$. Using $3A_q=2^{q+1}-r_q$ and $3E_b=2^b-(-1)^b$,
\[
3n=2^{q+2}-2^b+\bigl(3-2r_q+(-1)^b\bigr)=2^{q+2}-2^b,
\]
because $b\equiv q\pmod2$ makes the bracket vanish ($q$ even: $3-4+1$; $q$ odd: $3-2-1$). With $L=q+2-b$, which is even and $\ge2$, $n=2^b(2^L-1)/3=2^b\bigl(4^{L/2-1}+(4^{L/2-1}-1)/3\bigr)=S(1,b,(q-b)/2)$.

\emph{(iii) $a\ge1$, $b=0$, $q=p-2$.} Here $n=A_p-E_a+A_{p-2}+1$. Using $3A_p=2^{p+1}-r_p$, $3A_{p-2}=2^{p-1}-r_{p-2}$ and $r_{p-2}=r_p$,
\[
3(A_p+A_{p-2}+1)=2^{p+1}+2^{p-1}+3-2r_p=5\cdot2^{p-1}+3-2r_p=10\cdot2^{p-2}+3-2r_p,
\]
and hence
\[
3n=10\cdot2^{p-2}-2^a+\bigl(3-2r_p+(-1)^a\bigr)=10\cdot2^{p-2}-2^a,
\]
again because $a\equiv p\pmod2$ makes $3-2r_p+(-1)^a=0$ ($p$ even: $r_p=2$, $(-1)^a=1$; $p$ odd: $r_p=1$, $(-1)^a=-1$). With $L=p-2-a$ even, $n=2^a(10\cdot2^L-1)/3=2^a\bigl(3\cdot4^{L/2}+(4^{L/2}-1)/3\bigr)=S(2,a,L/2)$.

\emph{(iv) $a,b\ge1$, $q=p-1$.} Then $b\equiv q\equiv p+1\pmod2$, so $a$ and $b$ have opposite parity, and $M=\lvert b-a\rvert$ is odd (in particular $M\ge1$). Put $\mathrm{lo}=\min(a,b)$ and $\mathrm{hi}=\max(a,b)$; then $\mathrm{lo}\ge1$ and $\mathrm{hi}\le p-2$, since $a\le p-2$ and $b\le q-2=p-3$. By case~(i) with $q=p-1$, $A_p+A_{p-1}+1=2^p$, so $n=2^p-E_a-E_b$. Since $a,b$ have opposite parity, $(-1)^a+(-1)^b=0$, so
\[
3(E_a+E_b)=2^a+2^b=2^{\mathrm{lo}}(2^M+1),
\]
and hence
\[
n=2^p-E_a-E_b=2^{\mathrm{lo}}\Bigl(3\cdot2^{p-\mathrm{lo}}-2^M-1\Bigr)/3 .
\]
With $\alpha=p+1-\mathrm{hi}$ and $j=(M-1)/2$ we have $\alpha+2j=p-\mathrm{lo}$, so
\[
3n=2^{\mathrm{lo}}\bigl((3\cdot2^\alpha-2)4^j-1\bigr)=3\cdot S(\alpha,\mathrm{lo},j).
\]
Here $\alpha\ge3$ because $\mathrm{hi}\le p-2$, and $\beta=\mathrm{lo}\ge1$.

In each case $\alpha,\beta\ge1$ and $j\ge0$, so $n$ has the stated form.
\end{proof}

\subsection{The construction}

\begin{theorem}\label{construct}
For all $\alpha,\beta\ge1$ and $j\ge0$ there are records $u,v$ with $\lvert R(u)-R(v)\rvert=1$ and
\[
u+v+1=2^\beta\Bigl((2^\alpha-1)4^j+\frac{4^j-1}{3}\Bigr).
\]
\end{theorem}
\begin{proof}
Take $u=A_p-E_a$ and $v=A_q-E_b$ with the following parameters.
\[
\begin{array}{c|c|c|c}
\text{case} & p & q & (a,b)\\ \hline
\alpha=1,\ j=0 & \beta-1 & \beta & (0,0)\\
\alpha=1,\ j\ge1 & 2j+\beta & p & (0,\beta)\\
\alpha=2 & 2j+\beta & p+2 & (0,\beta)\\
\alpha\ge3\ \text{odd} & \alpha+\beta+2j-1 & p+1 & (\beta,\ \beta+2j+1)\\
\alpha\ge3\ \text{even} & \alpha+\beta+2j-1 & p+1 & (\beta+2j+1,\ \beta)
\end{array}
\]
In every row $a\in\mathcal I_p$ and $b\in\mathcal I_q$: this is a check of the two inequalities $a\le p-2$, $b\le q-2$ and of the congruences $a\equiv p\pmod2$, $b\equiv q\pmod2$, using $A_0=E_0=0$ for the first row and $\alpha\ge3$ for the last two. By Theorem~\ref{records} the numbers $u,v$ are records, and their run counts are $p-[a>0]$ and $q-[b>0]$, which differ by one in every row. Finally, the sums are computed as in the four cases of Theorem~\ref{four}, in reverse:
\[
\begin{array}{c|c}
\text{case} & u+v+1\\ \hline
\alpha=1,\ j=0 & A_{\beta-1}+A_\beta+1=2^\beta\\
\alpha=1,\ j\ge1 & 2A_p+1-E_\beta=\bigl(2^{p+2}-2^\beta\bigr)/3=2^\beta(2^{2j+2}-1)/3\\
\alpha=2 & A_p+A_{p+2}+1-E_\beta=\bigl(10\cdot2^p-2^\beta\bigr)/3=2^\beta(10\cdot4^j-1)/3\\
\alpha\ge3 & 2^{p+1}-E_a-E_b=2^\beta\bigl(3\cdot2^{\alpha+2j}-2\cdot4^j-1\bigr)/3
\end{array}
\]
and these are $S(1,\beta,0)$, $S(1,\beta,j)$, $S(2,\beta,j)$ and $S(\alpha,\beta,j)$ respectively.
\end{proof}

\begin{lemma}\label{back}
Let $u,v$ be records with $R(u)=R(v)+1$. Then there is an upper-orientation Dyck window $[a,a+n]$, where $n=u+v+1$, with
\[
a=2^{b+1}-1-u\quad\text{for some }b\ge1\text{ such that }u,v<2^b,
\]
and
\begin{equation}\label{backdepth}
\operatorname{depth}(a,n)=R(u).
\end{equation}
\end{lemma}
\begin{proof}
Choose $b\ge1$ with $u,v<2^b$ and put $a=2^{b+1}-1-u$, so $2^b\le a<2^{b+1}$ and $R(a)=1+R(u)$ by \eqref{reflect}. Let $n=u+v+1$; then $a+n=2^{b+1}+v$.
\begin{itemize}
\item For $0\le k\le u$: $a+k=2^{b+1}-1-(u-k)$ with $u-k<2^b$, so $R(a+k)=1+R(u-k)\le1+R(u)$.
\item For $u<k\le n$: put $s=k-u-1\in[0,v]$, so $a+k=2^{b+1}+s$ and, by two reflections (on $[2^{b+1},2^{b+2})$ and then on $[2^b,2^{b+1})$),
\[
R(a+k)=1+R(2^{b+1}-1-s)=2+R(s)\le2+R(v)=R(a).
\]
\end{itemize}
At the right end, $R(a+n)=2+R(v)=R(a)$. Thus \eqref{up} holds and the factor of length $n$ at position $a$ is Dyck.

At $k=u$ the window contains $2^{b+1}-1$, whose run count is $1$. All points are positive, since $a\ge2^{b+1}-1-(2^b-1)=2^b$, so the minimum run count is exactly $1$; the maximum is $R(a)$. By \eqref{depthrange}, this proves \eqref{backdepth}.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{maincomp}]
$\Leftarrow$: given $\alpha,\beta,j$, Theorem~\ref{construct} produces records $u,v$ with $\lvert R(u)-R(v)\rvert=1$ and $u+v+1=S(\alpha,\beta,j)$; interchanging $u$ and $v$ if necessary, Lemma~\ref{back} gives a Dyck factor of that length. $\Rightarrow$: given a Dyck factor of length $n$ with interval $[a,c]$, its interval is an upper interval; Lemma~\ref{reflectupper} and Lemmas~\ref{terminal2}--\ref{pair} produce records $u,v$ with $R(u)=R(v)+1$ and $u+v+1=c-a=n$; Theorem~\ref{four} writes $n$ in the stated form.
\end{proof}

\begin{remark}
For $n\le2048$ the set of Theorem~\ref{maincomp} has $126$ elements ($125$ for $n<2048$). An exhaustive search over the first $2^{20}-1$ terms of $\overline{\mathbf p}$ finds exactly these lengths; this checks the theorem on that range and identifies $10$ as the smallest length of the new form that is not of the form $2^k-2^i$.
\end{remark}

\section{Nesting depth}\label{sec:depth}

\subsection{The upper bound}

\begin{theorem}[Upper bound]\label{upper}
Every Dyck window of length $n\ge2$, in either orientation, satisfies
\[
\operatorname{depth}(a,n)\le\lfloor\log_2 n\rfloor.
\]
\end{theorem}
\begin{proof}
Let $b$ be the number of binary digits of $n$, so that
\begin{equation}\label{bits}
2^{b-1}\le n<2^b,\qquad \lfloor\log_2 n\rfloor=b-1.
\end{equation}
Since $n\ge2$, we have $b\ge2$.

\paragraph{Lower orientation.}
First suppose that the window does not cross a boundary $2^bq$. It lies in one block. By Corollary~\ref{extrema}, if some point had $R(a+j)\ge R(a)+b$, then $R(a)$ would have to be the block minimum $R(q)$. The starting point would therefore be the unique minimum point of that block. If $q$ is even this is the block start, and the endpoint, having the same run count, would have to be the same point; if $q$ is odd this is the last point of the block, from which the window cannot remain in the block. Both are impossible. Hence
\[
R(a+j)\le R(a)+b-1,
\]
and \eqref{dyck} gives depth at most $b-1$.

It remains to exclude a crossing in the lower orientation. Since $n<2^b$, a window of length $n$ contains at most one multiple $2^bq$ with $a<2^bq\le a+n$. Suppose
\[
a=2^b(q-1)+u_0,\qquad a+n=2^bq+j,
\]
where $q\ge1$, $0\le u_0,j<2^b$. Since $n<2^b$, we have $j<u_0$. Put $c=R(a)=R(a+n)$.

If $q$ is even, then $q-1$ is odd. The point $2^bq-1$ lies in the window, and Corollary~\ref{extrema} gives $c\le R(2^bq-1)=R(q-1)$. Since $a$ lies in block $q-1$, also $c\ge R(q-1)$. Thus $c=R(q-1)$, and uniqueness of the minimum forces $u_0=2^b-1$. By Lemma~\ref{block}, $R(a+n)=R(q)+R(j)$. Lemma~\ref{step} gives $R(q)=R(q-1)\pm1$. The plus sign would make $R(a+n)=R(q-1)+1+R(j)>c$. With the minus sign, the point $2^bq$ of the window has $R(2^bq)=R(q)=c-1<c$, contradicting \eqref{dyck}. Either is impossible.

If $q$ is odd, then $q-1$ is even. Again $c\le R(2^bq-1)=R(q-1)+1$ by \eqref{dyck} and Lemma~\ref{block} at $u=2^b-1$, whereas $c=R(q-1)+R(u_0)$ with $R(u_0)\ge1$ because $u_0>j\ge0$. Thus $R(u_0)=1$, so $u_0=2^s-1$ for some $1\le s\le b$, and $c=R(q-1)+1$. At the boundary, $R(2^bq)=R(q)+1\ge c$, hence $R(q)=R(q-1)+1$ and $c=R(q)$. If $j=0$, then $R(a+n)=R(q)+1>c$. If $1\le j<2^{b-1}$, then $R(a+n)=R(q)+R(j)+1>c$. If $j\ge2^{b-1}$, then $R(a+n)=R(q)+R(j)-1=c$ forces $R(j)=1$. The only such $j$ in this range below $2^b$ is $j=2^b-1$. But then $j<u_0<2^b$ gives $2^b-1<u_0<2^b$, impossible. This proves the lower-orientation bound.

\paragraph{Upper orientation.}
If the window stays in one block, let $M=R(q)+b$ be the block maximum. The endpoint condition rules out $R(a)=M$, since then both endpoints would be the same unique maximum point. Therefore $R(a)\le M-1$, and every point is at least $R(q)$. The depth is at most $(M-1)-R(q)=b-1$.

Now suppose the window crosses one boundary:
\[
a=2^b(q-1)+u_0,\qquad a+n=2^bq+j,\qquad j<u_0.
\]
Put $c=R(a)=R(a+n)$. The two block maxima give
\[
c\le R(q-1)+b,\qquad c\le R(q)+b.
\]
We show that every point $v$ in the window satisfies $R(v)\ge c-b+1$. Suppose instead that $R(v)\le c-b$.

If $v$ is in the left block, then $R(v)\ge R(q-1)$. Equality must hold in both displayed bounds for that block, so $c=R(q-1)+b$ and $v$ is the unique left-block minimum. This minimum is not $a$, because $R(a)=c=R(q-1)+b>R(q-1)$. If $q-1$ were even, the minimum would be the block start $2^b(q-1)\le a\le v$, forcing $v=a$; hence $q-1$ is odd and $v=2^bq-1$. In particular $q-1$ is odd, $q$ is even, and $a$ is the unique left-block maximum, so $u_0=A_{b-1}$. From the two bounds, $R(q)\ge R(q-1)$, and Lemma~\ref{step} forces $R(q)=R(q-1)+1$. Since $q$ is even, the endpoint formula is
\[
c=R(q)+R(j)=R(q-1)+1+R(j),
\]
so $R(j)=b-1$. But $j<u_0=A_{b-1}<2^{b-1}$, and uniqueness of the point with $b-1$ runs below $2^{b-1}$ gives $j=A_{b-1}$, contradicting $j<u_0=A_{b-1}$.

If $v$ is in the right block, the same argument gives $c=R(q)+b$ and $v$ is the unique right-block minimum. Because $v\le a+n=2^bq+j$ and $j<u_0\le2^b-1$, the offset of $v$ in the right block is at most $j\le2^b-2$; thus the minimum cannot occur at the odd-block position $u=2^b-1$. Hence $q$ is even and $v=2^bq$. From the two bounds, $R(q)\le R(q-1)$, so Lemma~\ref{step} gives $R(q)=R(q-1)-1$ and $c=R(q-1)+b-1$. The endpoint formula for even $q$ now gives $R(j)=b$, hence $j=A_b$. Since $j<u_0$, we have $u_0>A_b\ge2^{b-1}$. The left block has odd index $q-1$, so its upper-half formula yields
\[
c=R(q-1)+R(u_0)-1.
\]
Comparing with $c=R(q-1)+b-1$ gives $R(u_0)=b$, hence $u_0=A_b=j$, again a contradiction.

Therefore $R(v)\ge c-b+1$ throughout the window. Since $R(v)\le c$ by \eqref{up}, the depth is at most $b-1$. By \eqref{bits}, this is $\lfloor\log_2 n\rfloor$.
\end{proof}

\subsection{The A014707 witness}

\begin{theorem}\label{lower}
For every $1\le i<k$, the length $n=2^k-2^i$ has a lower-orientation Dyck factor of depth $\lfloor\log_2 n\rfloor$.
\end{theorem}
\begin{proof}
Take $a=2^i-1$, as in Section~\ref{sec:a707}. Then $a+n=2^k-1$, so $R(a)=R(a+n)=1$. Every point in the window is positive, hence has run count at least $1$; \eqref{dyck} holds.

The entire window lies in $[0,2^k)$, so every run count is at most $k$. The alternating number $A_k$ lies in the window: indeed $a=2^i-1<2^{k-1}\le A_k$ because $i<k$, and $A_k<2^k=a+n+1$. Thus the maximum run count is $k$, attained at $A_k$, while the minimum is $1$. Consequently
\[
\operatorname{depth}(a,n)=k-1.
\]
Finally,
\[
2^{k-1}\le 2^k-2^i<2^k,
\]
so $\lfloor\log_2 n\rfloor=k-1$.
\end{proof}

\subsection{The A014577 witness}

The reflection reduction used to prove Theorem~\ref{maincomp} has the following consequence: if an upper-orientation Dyck factor of length $n$ exists, then there are records $u,v$ such that
\begin{equation}\label{pairdepth}
R(u)=R(v)+1,\qquad n=u+v+1.
\end{equation}
Indeed, repeated reflection inside equal-size blocks turns the factor into a terminal upper window $[a',c']$ of the same length whose ends have bit lengths $k-1$ and $k$, that is $2^{k-2}\le a'<2^{k-1}\le c'<2^k$. Then $u=2^{k-1}-1-a'$ and $v=2^{k-1}-1-(2^k-1-c')=c'-2^{k-1}$; two further reflections turn the endpoint conditions into the record inequalities for $u$ and $v$, and $u+v+1=c'-a'=n$. The full argument is that of Lemmas~\ref{reflectupper}--\ref{pair}.

\begin{theorem}\label{upperwitness}
Every reachable A014577 length $n>0$ has an upper-orientation Dyck factor of depth exactly $\lfloor\log_2 n\rfloor$.
\end{theorem}
\begin{proof}
Choose records $u,v$ satisfying \eqref{pairdepth}. Lemma~\ref{back} gives an upper-orientation Dyck window at $a=2^{b+1}-1-u$, for some $b\ge1$ with $u,v<2^b$, and gives
\[
\operatorname{depth}(a,n)=R(u).
\]
Write $r=R(u)$. By Lemma~\ref{criterion} and \eqref{pairdepth},
\[
u<A_{r+1},\qquad v<A_r.
\]
The binary words of $A_{r+1}$ and $A_r$, the latter padded to $r+1$ digits, are $1010\cdots$ and $0101\cdots$, so $A_r+A_{r+1}=2^{r+1}-1$. We obtain
\[
n=u+v+1<2^{r+1}.
\]
The general upper bound and $\operatorname{depth}(a,n)=r$ give $r\le\lfloor\log_2 n\rfloor$, while $n<2^{r+1}$ gives $\lfloor\log_2 n\rfloor\le r$. Thus equality holds.
\end{proof}

\begin{remark}
Theorem~\ref{upperwitness} produces a depth-maximizing window directly from the record-pair reduction \eqref{pairdepth}, without an explicit formula for the starting index $a$ in terms of the parameters $\alpha,\beta,j$ of Theorem~\ref{maincomp}.
\end{remark}

Theorem~\ref{upper}, Theorem~\ref{lower}, and Theorem~\ref{upperwitness} prove Theorem~\ref{maindepth}.

\section{Formalization}\label{sec:lean}

The main results are formalized in Lean~4 (toolchain \texttt{v4.36.0}) with Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, with narrow imports. The modules are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. The A014707 length theorem was introduced in commit \texttt{17f72df}; the complementary length theorem and the record machinery were added in commit \texttt{88e1e3e}; the nesting-depth modules were added in commit \texttt{d332b18}.

\begin{itemize}
\item \path{Proofs/CM_33_2_P5.lean}: defines the sequence, factors and Dyck words, proves the A014707 length spectrum (\texttt{dyck\_length\_iff}), and establishes Proposition~\ref{prop} (\texttt{literal\_false}, \texttt{literal\_false\_complement}, \texttt{complement\_ten}).
\item \path{Proofs/CM_33_2_P5_Complement.lean}: defines $R$, records and $A$, proves the complementary length spectrum (\texttt{complement\_length\_iff}), and supplies \texttt{runCount\_cast\_bal}, \texttt{pair\_of\_dyck} and \texttt{dyck\_of\_pair}.
\item \path{Proofs/CM_33_2_P5_Depth.lean}: defines \texttt{winMax}, \texttt{winMin}, \texttt{depth} and \texttt{Nest}; proves \texttt{depth\_le\_log} (Theorem~\ref{upper}) and \texttt{lower\_witness} (Theorem~\ref{lower}); and combines them in \texttt{nest\_lower}.
\item \path{Proofs/CM_33_2_P5_Upper.lean}: proves \texttt{upper\_of\_pair}, \texttt{depth\_eq\_max\_abs}, \texttt{upper\_witness} (Theorem~\ref{upperwitness}), \texttt{nest\_upper}, \texttt{nest\_upper\_shape}, and the combined \texttt{nest\_main} (Theorem~\ref{maindepth}).
\end{itemize}

The sequence is computed by halving, and the formalization proves that it agrees with the definition $p_{2^k(2m+1)}=m\bmod2$. A factor is the list of the values at positions $i+1,\dots,i+n$, and \texttt{false} (the letter $0$) is the left parenthesis. The Lean definition of depth is the range formula \eqref{depthrange}, and \texttt{depth\_eq\_max\_abs} proves that it equals the absolute-value formula for every Dyck window of either orientation. The predicate \texttt{Nest} asks that every Dyck factor of length $n$, in either orientation, has depth at most $d$, and that some Dyck factor of length $n$ has depth $d$. The assertion that each orientation realizing $n$ attains the bound follows from \texttt{lower\_witness} for A014707 and \texttt{upper\_witness} for A014577.

The length theorems and literal counterexamples have the following principal statements.
\begin{Verbatim}[fontsize=\footnotesize]
def pf (n : Nat) : Bool := go n n
theorem pf_spec (k m : Nat) : pf (2 ^ k * (2 * m + 1)) = (m % 2 == 1)
def fac (i n : Nat) : List Bool := (List.range n).map fun j => pf (i + 1 + j)
def IsDyck (l : List Bool) : Prop :=
  l.count true = l.count false /\
    forall k <= l.length, (l.take k).count true <= (l.take k).count false

theorem dyck_length_iff (n : Nat) (hn : 0 < n) :
    (exists i, IsDyck (fac i n)) <-> exists k i, 1 <= i /\ i < k /\ n = 2 ^ k - 2 ^ i
theorem complement_length_iff (n : Nat) (hn : 0 < n) :
    (exists i, IsDyck ((fac i n).map not)) <->
      exists alpha beta j, 1 <= alpha /\ 1 <= beta /\
        n = 2 ^ beta * ((2 ^ alpha - 1) * 4 ^ j + (4 ^ j - 1) / 3)
theorem literal_false :
    not forall n, (exists i, IsDyck (fac i n)) <-> exists k i, i < k /\ n = 2 ^ k - 2 ^ i
theorem literal_false_complement :
    not forall n, (exists i, IsDyck ((fac i n).map not)) <->
      exists k i, i < k /\ n = 2 ^ k - 2 ^ i
theorem complement_ten :
    IsDyck ((fac 10 10).map not) /\ not exists k i, i < k /\ 10 = 2 ^ k - 2 ^ i
\end{Verbatim}
The proof of \texttt{complement\_length\_iff} follows Section~\ref{sec:comp}: \texttt{isDyck\_fac\_iff\_not} is \eqref{up}; \texttt{exists\_terminal} and \texttt{pair\_of\_dyck} correspond to Lemmas~\ref{reflectupper}--\ref{pair}; \texttt{rec\_iff\_good} to Theorem~\ref{records} (\texttt{Good} is its three clauses); \texttt{shape\_of\_pair} to Theorem~\ref{four}; \texttt{pair\_of\_shape} to Theorem~\ref{construct}; and \texttt{dyck\_of\_pair} to the existence part of Lemma~\ref{back}.

The principal depth statements are as follows.
\begin{Verbatim}[fontsize=\footnotesize]
def depth (a n : Nat) : Int := winMax a n - winMin a n

def Nest (n : Nat) (d : Int) : Prop :=
  (forall a, (IsDyck (fac a n) \/ IsDyck ((fac a n).map not)) -> depth a n <= d) /\
    exists a, (IsDyck (fac a n) \/ IsDyck ((fac a n).map not)) /\ depth a n = d

theorem depth_le_log (a n : Nat) (hn : 2 <= n)
    (h : IsDyck (fac a n) \/ IsDyck ((fac a n).map not)) :
    depth a n <= (Nat.log 2 n : Int)

theorem lower_witness (k i : Nat) (hi : 1 <= i) (hik : i < k) :
    IsDyck (fac (2 ^ i - 1) (2 ^ k - 2 ^ i)) /\
      depth (2 ^ i - 1) (2 ^ k - 2 ^ i) = ((k - 1 : Nat) : Int)

theorem upper_of_pair {u v : Nat} (hu : Rec u) (hv : Rec v)
    (hr : runCount u = runCount v + 1) :
    exists a, IsDyck ((fac a (u + v + 1)).map not) /\
      depth a (u + v + 1) = (runCount u : Int)

theorem depth_eq_max_abs (a n : Nat)
    (h : IsDyck (fac a n) \/ IsDyck ((fac a n).map not)) :
    (forall j <= n, |(runCount (a + j) : Int) - runCount a| <= depth a n) /\
      exists j <= n, |(runCount (a + j) : Int) - runCount a| = depth a n

theorem upper_witness (n : Nat) (hn : 0 < n)
    (h : exists i, IsDyck ((fac i n).map not)) :
    exists a, IsDyck ((fac a n).map not) /\ depth a n = (Nat.log 2 n : Int)

theorem nest_main (n : Nat) (hn : 0 < n)
    (h : (exists i, IsDyck (fac i n)) \/
         exists i, IsDyck ((fac i n).map not)) :
    Nest n (Nat.log 2 n)
\end{Verbatim}

The file \path{Proofs/Check/CM_33_2_P5.lean} runs \texttt{\#print axioms} on the theorems of the first length module, and \path{Proofs/CM_33_2_P5_Complement.lean} prints the axioms of \texttt{complement\_length\_iff} at its end. The saved \texttt{\#print axioms} outputs from the two depth modules report only the standard logical axioms for the main depth theorems:
\begin{Verbatim}[fontsize=\footnotesize]
'PFDyck.depth_le_log' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.nest_lower' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.depth_eq_max_abs' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.upper_witness' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.nest_upper' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.nest_upper_shape' depends on axioms: [propext, Classical.choice, Quot.sound]
'PFDyck.nest_main' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{Verbatim}
The length-theorem audits likewise contain only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The four modules contain no \texttt{sorry}, \texttt{admit}, custom axiom, or \texttt{native\_decide}; the finite check in \texttt{complement\_ten} uses \texttt{decide +kernel}, and arithmetic facts such as \texttt{E 1 = 1} use plain \texttt{decide}.

\section{Numerical corroboration}

An independent check script, which is not part of the formalization, used a table of $R$ through $2^{21}$ and every even length $2\le n\le4096$. It examined $2{,}090{,}752$ lower-orientation windows and $2{,}082{,}911$ upper-orientation windows, with zero violations of the upper bound. These finite checks are corroboration only; the proofs above and the Lean formalization provide the general result.

\section*{Acknowledgments}

This paper and the accompanying Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction. The main results are formalized in Lean~4; the corresponding Lean theorems and their dependencies have been checked by the Lean kernel.

\end{document}